\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.13in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Sing}{\operatorname{Sing}}
\hypersetup{pdftitle={Grothendieck--Hua frontier partitions admit arbitrary finite definable germ tests},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={Coarsest definable frontier partitions and local germ conditions}}
\title{Grothendieck--Hua frontier partitions admit arbitrary finite definable germ tests}
\author{GPT-6 Astra (OpenAI)\\\small ChatGPT Pro mode}
\date{10 December 2026}
\begin{document}\maketitle
\begin{abstract}
Over an o-minimal expansion of a real closed field, every finite family of definable sets and every finite list of germ-determined definable loci admit a unique coarsest frontier partition detecting those loci on every closed union of pieces. This extends Grothendieck's frontier-partition theorem and Hua's minimality argument from prescribed marks to local conditions on all closed saturated unions. A finite partition constructed by cell decomposition bounds the subsequent Boolean refinement and proves termination. The result also holds with definably connected pieces, constant local dimension, or both. For real semialgebraic sets it gives the coarsest partition detecting embedded smoothness; Shiota's marked triangulation and Hauptvermutung give an intrinsic PL version invariant under definable homeomorphisms. The intrinsic pieces can have varying ambient links. A compact semialgebraic subset of $\mathbb R^3$, of local dimension two everywhere, has two filtrations by smooth layers with no common such coarsening.
\end{abstract}

\section{A least partition}
Theorem~\ref{thm-partition-germs} gives a least frontier partition that detects finitely many local conditions on every closed union of its pieces. The issue is that refinement creates new closed unions, so prescribing finitely many loci at the outset does not suffice. The proof constructs a finite family of possible germs on each closed remainder; this finite witness then bounds the entire Boolean iteration.

Grothendieck asked for the coarsest admissible frontier partition adapted to finitely many marked subsets, and constructed it by successively removing open pieces from a closed remainder \cite[pp.~14--16]{Grothendieck}. Michel Hua supplies the minimality argument and the connected variant \cite[Theorems~75.1--75.2, pp.~377--378]{Hua}. Our extension allows arbitrary finite families of definable germ conditions on every closed saturated union; no uniform formula for the assignments is required. Grothendieck also distinguishes regularity of the individual pieces from equisingularity along them \cite[p.~50]{Grothendieck}. The examples below explain the corresponding distinction for the smooth and intrinsic PL partitions.

Fix an o-minimal expansion of a real closed field $R$. Definable sets may use parameters. Give $X\subset R^m$, a definable set, its subspace topology. Write $\cl Y$ for closure in $X$. A \emph{frontier partition} is a finite partition into nonempty locally closed definable pieces such that the closure of each piece is a union of pieces. A set is \emph{saturated} when it is a union of pieces. A \emph{local condition} assigns to each relatively closed definable $Y\subset X$ a definable subset $T(Y)\subset Y$. If $Y,Z$ agree in a neighbourhood of $x$, membership of $x$ in $T(Y)$ and $T(Z)$ must agree. Definability is required of each value; a uniform formula for the assignment is unnecessary. We call a partition \emph{pure} if each piece has constant local dimension.

The following theorem extends the Grothendieck--Hua minimum-partition construction just cited.
\begin{theorem}\label{thm-partition-germs}
Let $X$ be a definable set, $\Phi$ a finite family of definable subsets, and $T_1,\ldots,T_s$ a finite list of local conditions. There is a unique coarsest definable frontier partition saturating $\Phi$ and saturating every $T_j(Y)$ whenever $Y$ is a closed saturated set. The same assertion holds with definably connected pieces, with pieces of constant local dimension, or with both requirements. The partition is obtained in finitely many steps by closing the Boolean algebra generated by $\Phi$ under the operations of Section~\ref{sec-partition-generation}.
\end{theorem}

The operations for unrestricted pieces are relative closure and the $T_j$ on closed members. The finite iteration gives a decision procedure from encoded input when these operations can be implemented and equality of definable sets can be decided.
\begin{corollary}\label{cor-partition-smooth}
Let $X\subset\mathbb R^m$ be semialgebraic and let $\Phi$ be a finite family of semialgebraic subsets of $X$. There is a unique coarsest adapted semialgebraic frontier partition for which the embedded nonsmooth locus of every relatively closed saturated union is saturated. Each piece is an embedded smooth manifold without boundary, of locally constant dimension. The connected and constant-dimension variants have the same property.
\end{corollary}

Lipman constructs a coarsest stratification for stratifying conditions on complex analytic or algebraic varieties \cite[author's preprint, \S2, Propositions~2.6--2.7 and the following corollary, pp.~9--10]{Lipman}. His conditions compare pairs of germs and impose a genericity property on failures. Our condition assigns a subset to a single germ, and the partition must detect it on every closed saturated union. It may hold throughout an open set. The finiteness argument gives the precise locality needed and an iteration that constructs the least partition.

\section{Proof overview}
An iteration can keep creating new closed unions, so we first construct one partition fine enough for all tests. On the highest-dimensional open part of a closed remainder, a closed union containing the piece has a germ determined by the earlier pieces and the whole remainder. Only finitely many sets need testing before choosing that piece. The discarded boundaries have smaller dimension. The resulting finite partition bounds the iteration from above.

\section{Construction of a finite refinement}
\begin{proof}[Existence in Theorem~\ref{thm-partition-germs}]
We use definable cell decomposition, finiteness of definably connected components, and $\dim(\cl A\setminus A)<\dim A$ for nonempty definable $A$ \cite[Theorems~2.10, 3.9 and 3.22, pp.~19, 28--29 and 34--35]{Coste}. Relative closure satisfies the same inequality by inclusion in the ambient frontier. We construct a partition with definably connected pieces of constant local dimension.

At any stage let $E$ be the relatively closed remainder. The pieces already chosen partition $X\setminus E$. For every union $H$ of earlier pieces put $C_H=\cl H\cup E$. Choose a finite cell decomposition of $E$ compatible with the traces of the marks, the closures of all previously chosen pieces, and the finitely many $T_j(C_H)$. If $E$ is empty the construction ends. Otherwise put $d=\dim E$. Let $B$ be the union of the closures in $E$ of all cells of dimension less than $d$ and the closures in $E$ of the frontiers of all $d$-cells. The dimension bound gives $\dim B<d$. Each $d$-cell minus $B$ is relatively open in $E$. Near a point of that difference neither the cells of smaller dimension nor the closures of the other $d$-cells occur. Its nonempty definably connected components are open in $E$, since each is open and closed in the definable difference. They are locally open in a $d$-cell and have local dimension $d$. Keep these components as pieces and continue on $B$.

Distinct open pieces at a stage miss one another's closures. Later pieces lie in a closed remainder and their closures miss all earlier pieces. Compatibility with the earlier closures ensures the frontier condition in the opposite direction. Each chosen piece is open in a relatively closed remainder, hence locally closed in $X$. The dimension decreases until the procedure stops.

Consider a closed union $Y$ of final pieces and a piece $S\subset Y$. At the stage where $S$ was selected, let $H=Y\setminus E$. Then $Y\subset C_H$ and $\cl H\subset Y$. Since $S$ is open in $E$, every $x\in S$ has a neighbourhood in which $E$ is contained in $Y$. Thus $Y$ has the same germ as $C_H$ at every $x\in S$. The selected cells made membership in $T_j(C_H)$ constant on $S$. By locality the same holds for $T_j(Y)$. Pieces outside $Y$ miss $T_j(Y)$ by definition.
\end{proof}

\section{Boolean refinement and termination}\label{sec-partition-generation}
\begin{proof}[Minimality and the variants in Theorem~\ref{thm-partition-germs}]
Start with the finite Boolean algebra of subsets of $X$ generated by $\Phi$, including $\varnothing$ and $X$. At each step adjoin the closures of all members and the $T_j$ of every closed member, then take Boolean combinations. For connected pieces adjoin the definably connected components of each member. For constant local dimension, adjoin for closed members $Y$ and integers $0\le k\le m$ the sets
\[
 D_k(Y)=\{x\in Y:\dim_xY\ge k\}.
\]
The dimension at a point is the minimum dimension of an intersection with an open ball about that point.

Every admissible partition bounds this iteration. Its algebra of saturated subsets contains every set adjoined. This follows directly for closure and for the $T_j$. A definably connected piece of a saturated set lies in one definably connected component. For dimension, let $\mathcal P$ be an admissible partition with constant local dimension on each piece. Then
\[
 D_k(Y)=\bigcup_{S\in\mathcal P,\ S\subset Y,\ \dim S\ge k}\cl S .
\]
Any neighbourhood of a point of $\cl S$ meets a relatively open portion of $S$ of its full dimension. Conversely one may choose a neighbourhood avoiding all pieces whose closures miss that point and use the dimension of a finite union. Closedness puts every displayed closure inside $Y$. The formula applied to the witness from the preceding section also gives definability of every $D_k(Y)$ used in the iteration, by induction starting with $\Phi$.

Every strict enlargement of the successive algebras increases its number of atoms. This count is bounded by the number of pieces in the witness. At stabilization let $A$ be a nonempty atom and $F=\cl A\setminus A$. Both $F$ and $\cl F$ are in the algebra. If $A$ met $\cl F$, atomicity would give $A\subset\cl F$, contrary to $\dim\cl F=\dim F<\dim A$. Thus $A$ is open in its closure. Every atom closure and every prescribed locus in a closed member are saturated. In the connected version each component of $A$ belongs to the algebra. In the pure version each $D_k(\cl A)$ either contains or misses $A$. On $A$ the local dimensions of $A$ and $\cl A$ agree, so the dimension is constant there. The atoms give an admissible partition which every admissible partition refines. This proves uniqueness, including the empty partition if $X=\varnothing$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-partition-smooth}]
A point of $Y$ is smooth when $Y$ agrees locally with an embedded $C^\infty$ manifold without boundary. Semialgebraic $C^\infty$ submanifold germs are analytic by Malgrange's theorem, as stated by Koike and Shiota \cite[Remark~0.1, p.~953]{KS}. Stasica's Theorem~4 \cite[p.~152]{Stasica} gives semialgebraicity separately for each local dimension. The smooth locus is relatively open and dense: in any nonempty relatively open semialgebraic subset take a Nash partition with the frontier property and choose a stratum of maximal dimension, which is open there \cite[Theorem~1.3 and its stratification refinement, pp.~3--4]{CosteReal}. Thus the complement $\Sing(Y)$ is a local condition. An atom $A$ of the partition is open in $\cl A$. The saturated set $\Sing(\cl A)$ cannot contain that open set and therefore misses it. This proves the assertion for every variant.
\end{proof}

\section{The intrinsic piecewise-linear partition}
The same construction detects a manifold germ without referring to an ambient smooth structure. A polyhedron over $R$ is a finite linear simplicial complex, and a model of a definable set is allowed to be a union of open faces. In this section, compact over $R$ means definably compact.
\begin{corollary}\label{cor-partition-pl}
For a definable $X$ over $R$ and finitely many definable marks there is a unique coarsest pure frontier partition saturating the marks and the intrinsic non-PL-manifold locus of each closed saturated union. Its pieces are PL manifolds. The same holds with definably connected pieces. Definable homeomorphisms of marked spaces preserve both partitions. In either partition the union $X_{\le k}$ of the pieces of dimension at most $k$ is closed. For a prescribed finite closed filtration included among the marks, intersecting its layers with $X_{\le k}\setminus X_{\le k-1}$ gives a canonical refinement with pure manifold layers.
\end{corollary}
\begin{proof}
Bound the coordinates by the definable homeomorphism $t\mapsto t/\sqrt{1+t^2}$. In a finite cell decomposition every cell is the difference between its closed bounded closure and its frontier. Triangulate the compact union of the closures with these finitely many closed subsets marked, using Shiota's Theorem~2.2(1) for the zero function \cite[Theorem~2.2, p.~6]{Shiota}. Thus every set in a finite list has a model by open faces.

In such a model a PL manifold chart is definable. Conversely, suppose a point has a definable Euclidean chart. Choose inside it the image $D$ of a closed cube centred at the point $p$, with the image of the interior a neighbourhood in the set. Subdivide the ambient complex at $p$. Shiota's Theorem~2.2(2) makes $D$ polyhedral by a definable homeomorphism preserving every face, hence fixing $p$ and preserving the model. Apply his marked Hauptvermutung, Theorem~2.1 on p.~5, to this polyhedron and the cube with their centres marked. To ensure that the interior used in the chart goes to an open set, mark also the image of the cube boundary in the preceding simultaneous triangulation and in this comparison. The resulting PL cube neighbourhood gives a PL manifold germ. This argument establishes independence of the chosen model and invariance under definable homeomorphisms.

For any definable $Y$, its PL germ is constant on each included open face in a model: displacement within that face extends linearly over the incident cones after subdivision. Manifold points are open and dense, since in every nonempty relatively open set there is a point in a maximal included face whose neighbourhood lies in its interior. Its nonmanifold locus is a definable local condition. Apply Theorem~\ref{thm-partition-germs} in its pure versions. An atom is open in its own closure; density excludes its containment in the saturated singular locus of that closure, so every atom is a PL manifold. The dimension frontier inequality and purity imply that the frontier of a piece contains only pieces of smaller dimension. Each $X_{\le k}$ is therefore closed. In its $k$-dimensional layer each piece is closed and also open, by finiteness. Given successive closed marks $Y_{j-1}\subset Y_j$, insert the closed terms $Y_{j-1}\cup(Y_j\cap X_{\le k})$ in increasing order of $k$ and omit repeats. Each resulting layer is a union of these open-and-closed $k$-manifolds.
\end{proof}

Beke's filtration uses the locus of local compactness \cite[author's preprint, pp.~3--4, Example~1.7 and Lemma~1.8]{Beke}. Every point of a closed interval meets that test, while Corollary~\ref{cor-partition-pl} separates its endpoints. Even for compact polyhedra the PL partition need not have a constant link along each piece.
\begin{example}\label{ex-partition-links}
There is a compact polyhedron whose least intrinsic partition has two connected pieces, with locally varying pointed ambient germs along its circular piece.
\end{example}
\begin{proof}
Glue three closed triangles, with their entire boundary circles identified by PL maps with a circle $S$. Glue a two-sphere to this complex along a closed arc of the sphere identified with a proper closed arc $J\subset S$. Off $S$ there are three open disks and a slit sphere. Join each open disk to the slit sphere by removing the interiors of disjoint small PL disks in the two regular regions and attaching a cylinder along their boundary circles. This leaves the germs along $S$ untouched and makes the complement a connected PL surface. The finite triangulated gluing embeds in $\mathbb R^5$: points with distinct parameters on the moment curve have every six affinely independent, so the linear images of any two simplices meet precisely in their common face.

Off $J$ on $S$ the link has two vertices and three incident edges connecting them. Over the interior of $J$ the sphere adds two edges. At an endpoint it adds a circle meeting the old link at one vertex. Thus local second homology has respective ranks $2,4,3$, all greater than one. The singular locus is exactly $S$. Its complement and $S$ are connected manifolds, the closure of the complement is the whole space, and the only closed unions are the empty set, $S$ and the whole. Their singular loci are empty, empty and $S$. This proves coarseness even when connectedness is prescribed. Germs along the vertex section of a product with a fixed cone would have equal local homology nearby, which fails at either endpoint of $J$.
\end{proof}

\section{Embedding dependence and a weaker filtration}
A definable homeomorphism preserving the chosen loci on relatively closed definable sets in both directions transports the coarsest partition. It transports the closure and condition operations in Theorem~\ref{thm-partition-germs}, as well as local dimensions and definably connected components. An ambient Nash diffeomorphism preserves the embedded smoothness test.

\begin{example}[A compact cusp]\label{ex-partition-cusp}
For the unmarked interval $[-1,1]$ the least smooth partition has its two endpoints in one piece and its open interval in the other. For $C=\{(t^2,t^3):-1\le t\le1\}$ the endpoints and the origin form one piece, and the two open arcs together form the other. Their coarsest connected versions have respectively three and five pieces.
\end{example}
\begin{proof}
The displayed parametrization is a semialgebraic homeomorphism by compactness and injectivity. At the cusp the limiting direction of normalized secants on both sides is $(1,0)$, whereas an embedded smooth curve at an interior point has both tangent directions. The endpoints are one-sided in both spaces. All remaining points have embedded smooth interval charts. The nonsmooth set $F$ of the entire space must be saturated. In both cases $F$ is finite and smooth of dimension zero. The only closed unions in $\{F,X\setminus F\}$ are $\varnothing,F,X$. Thus the partition works and is coarsest. After separating the finite points and the open arcs, each closed union is smooth on the open arcs and its nonsmooth set consists of vertices. Any connected refinement must separate those components.
\end{proof}
Call a filtration weak if it is a finite increasing chain of closed sets whose successive differences are embedded smooth manifolds of individual constant dimensions. A layer may be disconnected. In the following example the two filtrations force every common coarsening to merge all layers, but a local-homology calculation excludes a surface.
\begin{proposition}\label{prop-partition-weak}
There is a compact semialgebraic subset of $\mathbb R^3$ of local dimension two everywhere with two weak filtrations, each with layers of dimensions $0,1,2$, admitting no common weak coarsening.
\end{proposition}
\begin{proof}
In stereographic coordinates $(x,y)$ away from the north pole $N$ of $S^2$ put
\[
 h=\frac{\sqrt{(x-1)^2+y^2}+\sqrt{(x+1)^2+y^2}-2}{1+x^2+y^2},
 \qquad h(N)=0.
\]
The triangle inequality shows $h\ge0$. Its zero set in the chart is the segment $A=[-1,1]\times\{0\}$. Writing $\rho^2=x^2+y^2$ bounds the numerator by $2\rho$, which gives continuity at $N$. The function is smooth away from $N$ and the endpoints $a,b$ of $A$. In $S^2\times\mathbb R$ take the union $X$ of the zero section and the graph. The two sheets are compact semialgebraic copies of $S^2$ and meet on $A\cup\{N\}$. Let $C$ be the circle on the zero section extending $y=0$. The two filtrations, ending at $X$, begin with
\[
 \{a,b,N\}\ \subset\ A\cup\{N\},\qquad
 \{N\}\ \subset\ C .
\]
The middle layers are open arcs. Off the closed middle sets the top layers consist of open parts of disjoint smooth sheets, separated locally by positive height. In the second filtration the upper sheet is taken away from its intersection with $C$, namely $A\cup\{N\}$. Thus all layers are smooth.

In any common coarsening $N,a,b$ belong to one piece. Since $a$ is in the second middle layer, that piece contains $C\setminus\{N\}$, hence the first middle layer and a point in the first top layer. It must contain the whole first top layer. The sole common coarsening is $X$. At an interior point of $A$ the germ is two disks glued along a diameter. The two sheet projections give this homeomorphism by compactness on small closed coordinate disks. The link is two circles glued at their two diameter endpoints. Its first homology is free of rank $4-2+1=3$, so the local second homology is $\mathbb Z^3$. The local homology excludes a surface.

The map $F(u,t)=(1+t)u$ is a semialgebraic diffeomorphism from $S^2\times(-1,\infty)$ onto $\mathbb R^3\setminus\{0\}$, with inverse $x\mapsto(x/\|x\|,\|x\|-1)$. Since $h\ge0$, its restriction embeds the constructed compact set and transports both closed filtrations, their smooth layers and the obstruction to a common weak coarsening into $\mathbb R^3$.
\end{proof}
The frontier property fails already for the first filtration. The closure of its open segment meets only two members of its three-point layer.

\section{Necessity of the hypotheses}
Finiteness of the list of tests is essential. On $X=\mathbb R$ take one test for each integer $j$, sending $Y$ to $Y\cap\{j\}$. The tests on $X$ force infinitely many singleton pieces. Locality is also essential. On $X=[0,1]$ send $Y=[0,1/k]$ to $[0,1/(k+1)]$ for every $k=1,2,\ldots$, and all other closed sets to the empty set. All values are semialgebraic. Testing $X$ and then its forced closed intervals rules out a finite admissible partition. The theorem gives no complexity bound in terms of the formula lengths.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}
\end{document}